\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{booktabs}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\title{The first packing--covering gaps for edge disks in chordal graphs}
\author{Zackary Loevseth}
\date{December 26, 2026}
\begin{document}
\maketitle

\begin{abstract}
For an edge of a graph, consider the disk of vertices within distance $k$ of at least one endpoint. Let $\tau_k$ be the minimum size of a set hitting every edge disk and $\nu_k$ the maximum number of disjoint edge disks. For every integer $k\geq1$, we prove that a connected chordal graph on at most $3k+5$ vertices satisfies $\tau_k=\nu_k$. The first failure is at order $3k+6$, necessarily with $(\tau_k,\nu_k)=(2,1)$; we characterize all exceptional graphs at that order, obtaining four isomorphism types for $k\geq2$ and sixteen for $k=1$. We also show the sufficient bound $\tau_k\leq\nu_k+1$ through order $5k+7$. The first order at which the gap can reach two is not determined here. The arguments use an ordinary tree of clique bags and are independent of finite graph enumeration. Independent exact computations corroborate the low-order cases and the first exceptions at radius two. The edge-disk min--max interpretation and closely related constructions are known; no priority claim for these refinements is made.
\end{abstract}

\section{Introduction and statements}
Throughout, graphs are finite, simple, connected and undirected, of order $n\geq2$. A graph is chordal if it has no induced cycle of length at least four. Distances count edges. For an edge $e=uv$ and a nonnegative integer $k$, define
\[
 C_k(e)=\{x\in V(G):\min(d(x,u),d(x,v))\leq k\}.
\]
Write $\tau_k(G)$ for the smallest number of vertices meeting every $C_k(e)$, and $\nu_k(G)$ for the largest number of edges with pairwise disjoint disks $C_k(e)$. Both are well-defined on the stated graph class, and
\[
 1\leq\nu_k(G)\leq\tau_k(G).
\]
The cover number is the distance-$k$ vertex cover number of Dallard, Krbezlija and Milani\v{c}~\cite{DKM}. As shown by Busch, Dragan and Sritharan~\cite[Lemma~17]{BDS}, the packing number equals the distance-$(2k+1)$ matching number, where edge separation is the minimum distance between endpoints. Indeed, two disks intersect exactly when some two endpoints of their edges have distance at most $2k$, by the triangle inequality and the midpoint of a shortest path. Their Theorem~18 proves equality for \emph{dually chordal} graphs at every positive radius. It does not establish equality for arbitrary chordal graphs. Our argument uses a different tree, whose nodes are clique bags rather than individual vertices.

The initial question was the derived finite comparison $\tau_2\leq\nu_2+1$ on connected chordal graphs of orders $2$ through $9$. It is not represented here as a conjecture of the cited authors. The following results give precise order thresholds, and the sharp equality threshold is independent of computation.

\newpage
\begin{theorem}\label{thm:main}
Let $G$ be a connected chordal graph of order $n\geq2$ and let $k\geq1$ be an integer.
\begin{enumerate}
\item If $n\leq3k+5$, then $\tau_k(G)=\nu_k(G)$.
\item If $n=3k+6$ and $\tau_k(G)>\nu_k(G)$, then $(\tau_k(G),\nu_k(G))=(2,1)$. Such graphs exist, and there are exactly four isomorphism types when $k\geq2$ and sixteen when $k=1$. They are described in Section~\ref{sec:boundary}.
\item If $n\leq5k+7$, then $\tau_k(G)\leq\nu_k(G)+1$.
\end{enumerate}
The first bound is sharp. The third bound is sufficient, not asserted sharp.
\end{theorem}

In particular at radius two equality holds through order eleven, and the additive-one bound holds through order seventeen. A family with gap two exists at order $6k+12$ (Section~\ref{sec:larger}), leaving its earliest order between $5k+8$ and $6k+12$, inclusive. At $k=2$ this leaves orders 18--23 unresolved before the example at order 24.

The boundary constructions are close to Construction 4.24 of \cite{DKM}, which uses a central clique and a doubled path for each original edge. At radius one, applying that construction to a triangle already gives the boundary example in which all possible attachments are present; larger gaps also follow from the cited construction by using a disjoint union of triangles in the starting graph. Neither these particular phenomena nor the use of clique bags, subtree min--max, or the edge-disk interpretation is claimed new. The refinements studied here are the sharp equality order, classification of the first failures, and the stated additive-one guarantee. Literature priority for those refinements has not been established. The proof presented below uses the shorter leaf-connector argument developed in the independent mathematical review of the original argument.

\section{From edge disks to clique-bag demands}\label{sec:bags}

We first recall the chordal representation needed in the proof. A vertex is simplicial if its neighbors form a clique. A connected noncomplete chordal graph has two nonadjacent simplicial vertices. One proof is by induction: choose a minimal vertex separator $S$ between two nonadjacent vertices, and let $A,B$ be the corresponding components of $G-S$. Minimality implies that each vertex of $S$ has a neighbor in both $A$ and $B$. If two vertices of $S$ were nonadjacent, the two shortest paths joining them with interiors in $A$ and $B$ would together form an induced cycle of length at least four. Thus $S$ is a clique. Apply induction to the smaller connected induced subgraphs on $A\cup S$ and $B\cup S$. In a complete subgraph choose any vertex outside $S$; otherwise at least one of its two nonadjacent simplicial vertices lies outside $S$. Such vertices are also simplicial in $G$ and the two chosen vertices are nonadjacent. The induction proves the assertion. Deleting a simplicial vertex preserves connectivity, by shortcutting paths through its neighbors, and yields a perfect elimination ordering.

Reverse that elimination ordering to build a tree $T$ of nonempty clique bags. Start with the last vertex in a singleton bag. Each returning vertex $v$ together with its current neighbor clique forms a new bag; attach it as a leaf to an earlier bag containing those neighbors. Such a bag exists inductively because every clique is contained in a bag. For each graph vertex $x$, the bags containing $x$ form a nonempty subtree $T_x$ of $T$, and two distinct graph vertices are adjacent exactly when their subtrees intersect.

Fix $k\geq1$ and abbreviate $\tau=\tau_k(G)$ and $\nu=\nu_k(G)$. For each edge $e$ put
\[
 I_e=C_{k-1}(e),\qquad D_e=\bigcup_{v\in I_e}T_v.
\]
The set $I_e$ is connected, so $D_e$ is a subtree. We call $D_e$ a \emph{demand}: the fundamental observation is
\begin{equation}\label{eq:hit}
 x\in C_k(e)\quad\Longleftrightarrow\quad T_x\cap D_e\ne\varnothing.
\end{equation}
Indeed, $C_k(e)$ is the closed neighborhood of $I_e$. Two disjoint demands give disjoint, mutually nonadjacent inner sets $I_e$; this does \emph{not} imply disjointness of the larger $C_k(e)$.

Let $m$ be the maximum number of pairwise disjoint demands. Exactly $m$ tree nodes suffice to meet every demand: root $T$, choose at each stage a remaining demand whose top node (nearest the root) is as deep as possible, and mark that node. Discard all demands containing the mark. Every remaining demand that intersected the chosen one contains the mark, since both of their top nodes are ancestors of an intersection point. Thus the chosen demands at distinct stages are disjoint, and the marks meet every demand. Conversely, disjoint demands require distinct marks. Choose any vertex in each marked bag, and apply \eqref{eq:hit} to obtain
\begin{equation}\label{eq:m}
 \tau\leq m.
\end{equation}

\begin{lemma}\label{lem:count}
For $m\geq2$ one has $n\geq m(k+1)+\tau$.
\end{lemma}
\begin{proof}
Choose $m$ disjoint demands and let their inner vertex sets be $I_1,\ldots,I_m$. They are pairwise disjoint and anticomplete. Their union has a nonempty complement by connectivity. For each $i$, take a shortest path from the endpoints of the defining edge to a vertex outside $I_i$. It contains one of the edge's endpoints and at least one vertex in each of the layers $1,\ldots,k-1$, and does not contain the other endpoint. Including both endpoints gives $|I_i|\geq k+1$.

Leave exactly $k+1$ vertices unselected in every $I_i$, and select all other vertices. Each connected component of the unselected graph has order $h\leq k+1$, since the parts are anticomplete. Each such component touches a selected vertex by connectivity. From the boundary vertex of a component, the distance within that component to the nearer endpoint of any internal edge is at most $h-2$: a shortest path to the edge omits its other endpoint. (An isolated unselected vertex has no internal edge.) The associated selected neighbor is therefore at distance at most $h-1\leq k$ from an endpoint of any such edge. All remaining graph edges already have a selected endpoint. The chosen vertices cover all disks using $n-m(k+1)$ vertices, proving the claim.
\end{proof}

\section{A smallest connecting subtree and the first gap}\label{sec:connectors}

Choose a connected subtree $H\subseteq T$ with the smallest number of nodes among subtrees meeting every demand. Project the $m$ marks to their nearest points in $H$. This keeps every hit, because a demand containing a marked node and meeting $H$ contains its projection. Thus $H$ contains an optimal set of $m$ marks. If $H$ is a singleton, then $\tau=\nu=1$.

Otherwise each leaf $p$ of $H$ has a private demand $D_p$ with $D_p\cap H=\{p\}$, since deleting that leaf would otherwise preserve all hits. Every leaf must be marked. Private demands for distinct leaves are disjoint: each lies in the outer side of the cut made by deleting its incident edge of $H$. Write $L$ for the number of leaves, so $L\leq m$. If $x$ hits both private edge disks of leaves $p,q$, then $T_x$ meets their demands, lies across both outer cuts, and contains the entire path between $p,q$ in $H$. In particular one such vertex can replace the two leaf marks.

\begin{lemma}\label{lem:path}
If $H$ is a path, then $\tau=\nu$.
\end{lemma}
\begin{proof}
Each demand meets $H$. If a vertex subtree $T_x$ misses $H$, any demand meeting $T_x$ must contain the unique projection of $T_x$ onto $H$. Thus $x$ may be replaced by any vertex in that projection bag, preserving every hit. When both subtrees meet $H$, they intersect if and only if their traces on $H$ intersect, by projecting an intersection point onto $H$. We may therefore work with the demand intervals and the available graph-vertex intervals on the line $H$. Every node has at least one available interval.

Choose a remaining demand interval with earliest right endpoint $b$, then an available interval meeting that demand and having largest possible right endpoint $r$. Any remaining demand missed by that selection starts strictly beyond $r$: it cannot end to the left of the chosen interval, since its right endpoint is at least $b$. No available interval meeting the first demand reaches such a missed demand. This conclusion also holds for original vertex subtrees missing $H$, by the replacement observation. Repeating after deleting the hits gives selected graph vertices hitting every demand and an equal number of demands whose edge disks are pairwise disjoint. Thus $\tau=\nu$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}, parts 1 and the order assertion of part 2]
Suppose $n\leq3k+6$ and $\tau>\nu$. If $m\geq4$, then Lemma~\ref{lem:count} and $\tau\geq2$ give $n\geq4(k+1)+2>3k+6$, a contradiction. The path case is settled and the number of leaves of $H$ is at most $m$. Hence $m=L=3$. If all three private edge disks are pairwise disjoint, then $\nu\geq3$, contradicting \eqref{eq:m} and the gap. Otherwise one vertex hitting a private pair, and one vertex from the third leaf bag, hit all demands. Thus $\tau\leq2$, so necessarily $(\tau,\nu)=(2,1)$.

Let $p,q,r$ be the three leaves and $I_p,I_q,I_r$ their private inner vertex sets. Because $\nu=1$, for each pair of leaves choose a graph vertex hitting the corresponding pair of private disks. These three vertices have the following properties.
\begin{itemize}
\item They all lie outside the three inner sets: every vertex of one has its entire subtree contained in that private demand, which is disjoint from the other two.
\item They are distinct: a vertex hitting all three private disks has a subtree containing the three leaf paths in $H$, and hence all of $H$. This would give $\tau=1$.
\item They form a clique: the three subtrees all contain the unique branch node of $H$.
\end{itemize}
The three inner sets each contain at least $k+1$ vertices, by the argument of Lemma~\ref{lem:count}. The three distinct connectors are outside them, so $n\geq3(k+1)+3=3k+6$. This proves equality through $3k+5$.

At equality each inner set has exactly $k+1$ vertices, and the only remaining vertices are the three connectors, a central triangle. Each private disk meets this triangle in exactly its associated pair: the third connector cannot hit all three private disks, as that would cover $H$. By \eqref{eq:hit}, or directly by the closed-neighborhood relation, a central vertex belongs to the disk precisely when it has a neighbor in its inner set.
\end{proof}

\section{Classification at the boundary}\label{sec:boundary}

We describe the graphs forced by the equality case in Section~\ref{sec:connectors}. Each has a central triangle, with one connected, private part for each unordered central pair. Distinct parts are anticomplete, and each part attaches precisely to the vertices of its corresponding pair.

\paragraph{Radius $k\geq2$.}
For each central pair its part contains exactly the two endpoints of the private edge and one vertex at every positive distance layer $1,\ldots,k-1$ from that edge. Write the vertices in order from farthest to nearest, then the two endpoints, with the endpoint neighboring layer 1 first. This forces a path $z_0,\ldots,z_k$. Edges cannot skip distance layers; the only possible additional edge is $z_{k-2}z_k$. Only $z_0$, at distance $k-1$ from the private edge, can attach to the center, since attaching a connector to a closer vertex would put it in the inner set. Thus $z_0$ is adjacent to both members of the associated central pair, and to no other central vertex. The optional chord is independent in each of the three parts.

\paragraph{Radius $k=1$.}
Each part consists of two adjacent vertices. One endpoint must be adjacent to both vertices of its associated central pair. Otherwise the path through the two endpoints and the edge of the central pair give an induced cycle of length four, contradicting chordality. The other endpoint attaches to any subset of the associated pair. This is the complete list of possibilities: every pair receives exactly such a two-vertex part. If both endpoints see both central vertices, the endpoints are interchangeable.

\begin{proof}[Attainment and counting]
Take any of the described graphs. To see chordality, eliminate the ends of each part from the far end toward the center; this ordering remains valid when the terminal chord is present. For $k=1$, eliminate the endpoint with fewer outside neighbors first, then its partner. All later neighborhoods are cliques until only the central triangle remains. The construction is connected and chordal.

In each part the terminal edge (the private edge, or the edge of the two-vertex part when $k=1$) has disk consisting of the whole part and its associated central pair, and no other vertices. In fact its endpoints are at distance $k-1$ from the attachment vertex in the $k\geq2$ case, measured from the nearer endpoint, so reaching any vertex outside its own part and pair costs at least $k+1$ steps. The same claim for $k=1$ is direct. Every other disk contains the entire central triangle: a nonterminal internal edge has at least one endpoint at distance at most $k-2$ from the attachment vertex, and an attachment or central edge already touches the triangle. The three terminal disks therefore intersect pairwise with no common vertex, all other disks contain the triangle, and any two central vertices hit everything. This proves $(\tau,\nu)=(2,1)$.

For $k\geq2$, the three choices of presence or absence of the terminal chord are permuted arbitrarily by permutations of the central triangle. The number of present chords distinguishes the four possibilities by total edge count. Thus there are exactly four types.

For $k=1$, the central triangle is intrinsic: its vertices, and only its vertices, have degree at least four (a part vertex has degree at most three). For each central pair independently select which of its vertices also meets the second endpoint of the part. Encode these options by selecting any subset of the six directed arcs on the central triangle; opposite arcs may both occur. This is an equivalent encoding of the four choices on each pair. Permutations of the triangle act on these arc selections, and there is no further distinction from exchanging indistinguishable part endpoints. The identity fixes $2^6=64$ subsets, each transposition acts in three two-cycles and fixes $2^3=8$, and each three-cycle acts in two three-cycles and fixes $2^2=4$. Burnside's lemma gives
\[
 \frac{64+3\cdot8+2\cdot4}{6}=16
\]
isomorphism types. This completes part 2 of Theorem~\ref{thm:main}.
\end{proof}

\section{An additive-one guarantee and larger gaps}\label{sec:larger}

\begin{proof}[Proof of Theorem~\ref{thm:main}, part 3]
Suppose $n\leq5k+7$. If $m\geq5$, then Lemma~\ref{lem:count} gives $\tau\leq n-m(k+1)\leq2$, as required. For $m\leq4$, the path case is settled. Otherwise the smallest connecting subtree $H$ has three or four leaves.

If $\nu=1$, each pair of private edge disks has a common hitter, whose vertex subtree contains the leaf path between them. Two leaf paths suffice to cover $H$: for three leaves use the two paths sharing a fixed leaf; for four leaves, pair across the two branch nodes, or pair arbitrarily when there is a single branch node. Indeed suppressing degree-two nodes leaves a star in the single-branch case, or two joined degree-three vertices in the two-branch case. Hence two graph vertices suffice to meet all demands and $\tau\leq2$.

If $\nu=2$, some pair of the at least three private edge disks intersects. Replace their two leaf marks by a common hitter, keeping the other marks, to get $\tau\leq m-1\leq3$. If $\nu\geq3$, use $\tau\leq m\leq4$. In all cases $\tau\leq\nu+1$.
\end{proof}

\begin{proposition}
For every integer $k\geq1$ and integer $r\geq1$, there is a connected chordal graph of order $r(3k+6)$ with $(\tau_k,\nu_k)=(2r,r)$.
\end{proposition}
\begin{proof}
Take $r$ copies of any one boundary construction and join their central triangles into a single clique, without altering any other incidences. Eliminate the parts in the same orders as above; the graph is connected and chordal. Each terminal disk remains exactly its own part and central pair, while every other disk contains the entire enlarged central clique. (For a nonterminal internal edge at radius $k\geq2$, the nearer endpoint reaches its associated central pair within $k-1$ steps, so it reaches every other clique vertex within $k$ steps.)

The three terminal disks of each block require two vertices of that block to cover them, since they intersect pairwise with empty triple intersection. Distinct blocks' terminal disks have disjoint unions; choosing two center vertices in each block covers all disks. Thus $\tau_k=2r$. Taking one terminal disk from each block gives $\nu_k\geq r$. No packing can contain two terminal disks in one block, and any nonterminal disk meets every terminal disk and every other nonterminal one. Therefore $\nu_k=r$.
\end{proof}
This yields a gap of two at order $6k+12$ but does not exclude any order above $5k+7$ and below $6k+12$. We credit the known central-clique attachment approach in \cite{DKM}; unbounded gaps alone also follow from that approach.

\section{Finite verification and its limits}
The paper proof does not use finite computation. Here we record independent exact checks as supplementary corroboration. At $k=2$, the original finite census of all $13{,}878$ connected chordal isomorphism classes of orders 2 through 9 gave $13{,}837$ classes with $(\tau_2,\nu_2)=(1,1)$ and 41 with $(2,2)$. The generator attached simplicial vertices to cliques with isomorphism reduction. A second exact method computed distances and searched hitting and packing subfamilies, retaining explicit certificates. For equal objectives, equal-sized cover and packing witnesses themselves certify optimality.

The separate independent reviewer filtered all $273{,}192$ connected non-isomorphic graph records of orders 2 through 9 from McKay's graph catalogues~\cite{McKay}, using a direct chordality test. The optimization used the equivalence between hitting all edge disks and making the vertices outside the chosen $k$-neighborhood union independent; packing was checked by endpoint distances. A separate isomorphism linkage matched the complete small census one-to-one, recomputed $226{,}156$ disk masks, and validated all supplied witnesses. A further scan processed the connected chordal catalogue files at orders 10 through 12, with chordality and connectivity tested on every input row and the four exceptional order-12 graphs identified up to isomorphism. Catalogue completeness matters for these counts, not for the analytic classification. The radius-two totals are:
\[
\begin{array}{r r r r r r}
\toprule
n &\text{records}&(1,1)&(2,2)&(3,3)&(2,1)\\
\midrule
2\text{--}7&353&353&0&0&0\\
8&1{,}614&1{,}611&3&0&0\\
9&11{,}911&11{,}873&38&0&0\\
10&109{,}539&109{,}068&471&0&0\\
11&1{,}247{,}691&1{,}242{,}404&5{,}287&0&0\\
12&17{,}566{,}431&17{,}505{,}250&61{,}167&10&4\\
\bottomrule
\end{array}
\]
The four strict gaps at order twelve have 15, 16, 17 and 18 graph edges, as predicted. The separate $k=1$ test on orders 2 through 9 identified precisely the sixteen strict gaps at order nine and matched the 64 labeled central choices.

The independent review also replayed Lean 4.24.0 checks in 55 batches for 2,179 distinct extracted finite certificate tuples and three conditional arithmetic implications. These are checks of finite predicates and arithmetic. Separately, Lean 4.37.0-rc1 checks ten general components: the exact graph-distance disk intersection and closed-neighborhood identities, the disk-to-demand equivalence conditional on a bag representation, anticompleteness of disjoint demands' inner sets, and the finite interval greedy hitting--packing theorem with optimality against all competing covers and packings. Graph-to-table translation, chordal clique-tree existence and projection, exhaustiveness of the census, the order thresholds, and classification are not end-to-end formalized. We make no claim of a Lean-certified general theorem.

\section*{Reproducibility}
The original research and separate verification packets retain the finite masks, graph encodings, cover and packing witnesses, scripts and computations. The mathematical proofs above are independent of the numerical census.

\paragraph{AI assistance.}
I designed the AI orchestration, including the research instructions and verification workflow. OpenAI GPT models contributed to the mathematical arguments, computational checks, manuscript preparation and Lean formalization. Separate AI-assisted reviewers checked the arguments and evidence.

\section*{Public Lean source and mechanical verification}
The companion contains 10 named theorem statements, with precise hypotheses and limitations in its repository. The immutable \href{https://github.com/ZackaryLoevseth/q548-chordal-edge-disks-lean/tree/0ad749101e040ce655ae8b2a62aef1b2aa5ec68a}{Lean source} and \href{https://github.com/ZackaryLoevseth/q548-chordal-edge-disks-lean/actions/runs/52159099518}{full mechanical preflight run} give the exact verification record. The formalization covers only its stated components, not the entire manuscript.

\end{document}